\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,microtype,needspace}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A support reduction for circulant weighing matrices of order pq},pdfauthor={Mohit Dutta},pdfsubject={Circulant weighing matrices and nonexistence results},pdfkeywords={circulant weighing matrices, cyclotomic fields, support reduction}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\CW}{\operatorname{CW}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\title[Circulant weighing matrices of order $pq$]{A support reduction for circulant weighing matrices of order $pq$}
\author{Mohit Dutta}
\address{Independent researcher, Kolkata, India}
\begin{document}
\begin{abstract}
Let $p$ and $q$ be distinct odd primes, with $q\geq5$, and let $s$ be a positive integer not divisible by $p$. Suppose that every prime divisor $l\ne q$ of $s$ is a primitive root modulo $q$ and that its order modulo $p$ is relatively prime to $q-1$. We show that the first row of a circulant weighing matrix of order $pq$ and weight $s^2$, if one exists, is supported on a coset of the subgroup of order $p$. Existence at order $pq$ is therefore equivalent to existence at order $p$ with the same weight. The argument passes from two character evaluations to a restriction on the coefficients of the first row, and is valid also when $q$ divides $s$. In particular, it proves the nonexistence of $\CW(155,100)$ and $\CW(1397,484)$. We give further applications, including an infinite family of excluded parameters, and discuss the relation of the reduction to known multiplier theorems.
\end{abstract}
\maketitle
\section{Introduction}
The problem of deciding which pairs of integers $(n,k)$ admit a circulant weighing matrix has led to a number of useful arithmetic restrictions on the order and weight. A restriction on the support of the first row is particularly valuable: it may reduce the original existence question to one at a smaller order, even when the elementary necessary conditions on $n$ and $k$ are satisfied. The present paper concerns such a reduction when the order is the product of two distinct odd primes.

Recall that a circulant weighing matrix $\CW(n,k)$ is an $n\times n$ circulant matrix $W$ with entries in $\{0,1,-1\}$ satisfying
\begin{equation}\label{eq:matrix}
WW^T=kI_n.
\end{equation}
If $b_0,\ldots,b_{n-1}$ is its first row, with indices taken modulo $n$, the identity above is equivalent to the vanishing of all its nontrivial cyclic correlations and to the requirement that precisely $k$ entries be nonzero. In particular,
\[
\left(\sum_{j=0}^{n-1} b_j\right)^2
=\sum_{h=0}^{n-1}\sum_{j=0}^{n-1}b_jb_{j+h}=k.
\]
Thus the weight is necessarily a square, say $k=s^2$ with $s>0$. The sign of the entire row may be chosen so that its sum is $s$, in which case the numbers of entries equal to $1$ and $-1$ are $(s^2+s)/2$ and $(s^2-s)/2$, respectively.

Our starting point is the pair $(155,100)$, which appears among the open cases in Table~10 of Arasu, Gordon and Zhang \cite{AGZ}. The order $155=31\cdot5$ permits the entries of the first row to be arranged in $31$ blocks, each indexed by the residues modulo $5$. A rotation within each block is then induced by a single cyclic shift of the original row. If a common translation of the row could be chosen so that every block had the form $(c,d,d,d,d)$, the corresponding cyclic correlation would be a sum of terms of the form
\[
2cd+3d^2.
\]
For $c,d\in\{0,1,-1\}$ this expression is nonnegative, and it is strictly positive unless $d=0$. Orthogonality would therefore force each block to have at most one nonzero entry. The required $100$ nonzero entries could not be accommodated in the remaining $31$ positions.

The difficulty is to derive the indicated block structure without presupposing a symmetry of the row. We do so by considering its polynomial at two pairs of roots of unity. The first evaluation permits a normalization of the row; the second is shown to possess the same invariance by comparing its prime ideal factors and reducing at a prime above $p$. The two evaluations together then determine the required symmetry of each block. This last passage is important, since an equality of character values alone does not ordinarily imply equality of the individual coefficients.

The method works at order $pq$ when the nonzero residues modulo $q$ can be cycled by an automorphism that fixes the relevant prime ideals in the cyclotomic field. It does not require that $q$ be relatively prime to the weight. Support reductions for circulant weighing matrices and the multiplier methods that underlie them have been studied by Arasu \cite{Arasu}, Arasu and Ma \cite{AM}, and Tan \cite{Tan}; see also \cite{AGZ}. The argument also uses elementary cyclotomic field techniques related to the field descent method of Leung and Schmidt \cite{LS}. The result below gives a direct proof in the two-prime setting. Its relationship with these earlier results, including cases in which the same conclusions follow from classical multipliers, is considered in Section~\ref{sec:prior}.

\section{The support reduction theorem}
For a prime $v$ and an integer $l$ not divisible by $v$, write $\ord_v(l)$ for the least positive integer $h$ such that $l^h\equiv1\pmod v$. A circulant weighing matrix is called \emph{proper} if the support of its first row is not contained in a coset of any proper subgroup of the cyclic group of positions.

\Needspace{6\baselineskip}
\begin{theorem}\label{thm:main}
Let $p$ and $q$ be distinct odd primes with $q\geq5$, and let $s$ be a positive integer such that $p\nmid s$. Suppose that for each prime divisor $l$ of $s$ with $l\ne q$,
\begin{equation}\label{eq:condition}
\ord_q(l)=q-1,\qquad \gcd\bigl(\ord_p(l),q-1\bigr)=1.
\end{equation}
Then the support of the first row of every $\CW(pq,s^2)$ lies in a coset of the subgroup of order $p$. Consequently, a $\CW(pq,s^2)$ exists if and only if a $\CW(p,s^2)$ exists. In particular, if $s^2>p$, then no $\CW(pq,s^2)$ exists.
\end{theorem}

The conclusion concerns the support of every possible row, rather than merely the existence of a particular construction. In the terminology just introduced, a matrix satisfying the hypotheses cannot be proper. Notice also that the arithmetic conditions in \eqref{eq:condition} exclude $q$ from the primes to be tested. It is this allowance which makes the theorem applicable to the mixed weights $100$ and $484$ considered below.

\section{Proof of the support reduction}
By the Chinese remainder theorem, the positions of the first row can be indexed by
\[
(x,y)\in(\Z/p\Z)\times(\Z/q\Z).
\]
Let $b_{x,y}\in\{0,1,-1\}$ denote the entry at position $(x,y)$, and set
\begin{equation}\label{eq:polys}
 B_x(Y)=\sum_{y=0}^{q-1}b_{x,y}Y^y,\qquad
 A(X,Y)=\sum_{x=0}^{p-1}B_x(Y)X^x.
\end{equation}
All indices are taken modulo their respective primes. The weighing condition is equivalent to
\begin{equation}\label{eq:corr}
\sum_{x=0}^{p-1}\sum_{y=0}^{q-1}b_{x,y}b_{x+h,y+k}
=\begin{cases}s^2,&(h,k)=(0,0),\\0,&(h,k)\ne(0,0).\end{cases}
\end{equation}
For roots of unity $R,T$ with $R^p=T^q=1$, conjugation sends $R$ and $T$ to their inverses. Expanding the product of the two row polynomials gives
\[
A(R,T)\overline{A(R,T)}
=\sum_{h=0}^{p-1}\sum_{k=0}^{q-1}R^hT^k
  \sum_{x=0}^{p-1}\sum_{y=0}^{q-1} b_{x+h,y+k}b_{x,y}.
\]
By \eqref{eq:corr}, all terms except $(h,k)=(0,0)$ vanish. Hence
\begin{equation}\label{eq:abs}
A(R,T)\overline{A(R,T)}=s^2.
\end{equation}
Fix a primitive $p$-th root of unity $r$ and a primitive $q$-th root of unity $w$. Let
\[
 L=\Q(w),\qquad K=\Q(r,w),\qquad U=A(1,w),\qquad V=A(r,w).
\]
The rings of integers of $L$ and $K$ are $\Z[w]$ and $\Z[r,w]$, respectively. The degrees of these fields are $q-1$ and $(p-1)(q-1)$. In particular, $[K:L]=p-1$. Both $U$ and $V$ are algebraic integers, and every conjugate of either has absolute value $s$, by \eqref{eq:abs}.

We shall use unique factorization of nonzero ideals into prime ideals and standard cyclotomic-field facts (see \cite{Wash}). We also recall the following elementary form of Kronecker's theorem.
\Needspace{6\baselineskip}
\begin{lemma}\label{lem:kron}
A nonzero algebraic integer all of whose conjugates have absolute value one is a root of unity.
\end{lemma}
\begin{proof}
Let $z$ be such an integer, with conjugates $z_1,\ldots,z_d$. For each positive integer $j$, the polynomial $\prod_{i=1}^d(T-z_i^j)$ is monic with integer coefficients: its coefficients are algebraic integers fixed by every automorphism of a normal closure. The absolute value of the coefficient of $T^{d-i}$ is at most $\binom di$. Hence only finitely many such polynomials can occur. Their roots form a finite set containing every $z^j$. Two distinct positive powers of $z$ are equal, so $z$ is a root of unity.
\end{proof}

We begin with the evaluation $U$. Only the splitting of rational primes in $L$ is needed at this stage. The normalization obtained here will subsequently determine the root of unity arising in the comparison of $V$ with its image under a field automorphism.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:U}
A common translation of the $y$ coordinate, followed if necessary by multiplication of the entire row by $-1$, gives $U=s$.
\end{lemma}
\begin{proof}
For each prime $l\mid s$, there is exactly one prime ideal above $l$ in $\Z[w]$. For $l=q$, this follows from total ramification. If $l\ne q$, the first condition in \eqref{eq:condition} says that the primitive $q$-th roots form a single orbit under the Frobenius map in characteristic $l$. Equivalently, the polynomial $1+Y+\cdots+Y^{q-1}$ is irreducible modulo $l$, so there is a single prime above $l$.

Complex conjugation therefore fixes every prime ideal above a divisor of $s$. From $U\overline U=s^2$, every prime ideal divisor of $(U)$ lies above a divisor of $s$. It follows that $(U)=(\overline U)$ and
\[
(U)^2=(s)^2.
\]
Unique factorization of ideals gives $(U)=(s)$. Thus $U/s$ is a unit of $\Z[w]$. All its conjugates have absolute value one. By Lemma~\ref{lem:kron}, it is a root of unity, and the roots of unity of $\Q(w)$ are precisely $\pm w^j$. Hence $U=\pm sw^j$ for some integer $j$.

Translating every row position by $(0,-j)$ multiplies $U$ by $w^{-j}$. Changing the overall sign when needed gives $U=s$. Both operations preserve all cyclic correlations and the number of nonzero entries.
\end{proof}

Let $a$ be a generator of the multiplicative group of nonzero residues modulo $q$. Define the automorphism $g$ of $K$ by
\begin{equation}\label{eq:g}
g(r)=r,\qquad g(w)=w^a.
\end{equation}
Such an automorphism exists by the Chinese remainder theorem and has order $q-1$. Its restriction to $L$ generates the Galois group of $L$ over $\Q$.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:prime}
The automorphism $g$ fixes every prime ideal of $\Z[r,w]$ lying above a prime divisor of $s$.
\end{lemma}
\begin{proof}
Let $P$ be a prime ideal above a rational prime $l\mid s$. First suppose $l=q$. The residue field has characteristic $q$, so $w\equiv1\pmod P$, since $T^q-1=(T-1)^q$ in that characteristic. As $g$ fixes $r$ and maps $w$ to $w^a$, it follows that $g(z)\equiv z\pmod P$ for every $z\in\Z[r,w]$. Thus $g(P)\subseteq P$ and equality follows from the finite order of $g$.

Now suppose $l\ne q$. Since $p\nmid s$, we also have $l\ne p$. Put $h=\ord_p(l)$. By \eqref{eq:condition}, $l^h$ generates the multiplicative group modulo $q$: its order there is $(q-1)/\gcd(h,q-1)=q-1$. Choose a positive multiple $e$ of $h$ such that
\[
l^e\equiv 1\pmod p,\qquad l^e\equiv a\pmod q.
\]
In the residue field of $P$, the map taking an element to its $l^e$-th power is an iterated Frobenius map. On the generators $r,w$ it agrees with $g$, and it fixes the residues of rational integers. Consequently $g(z)\equiv z^{l^e}\pmod P$ for every $z\in\Z[r,w]$. In particular $g(P)\subseteq P$. Again the finite order of $g$ implies $g(P)=P$.
\end{proof}

Fix the normalized row supplied by Lemma~\ref{lem:U}, so that $g(U)=U=s$. The preceding lemma ensures that $V$ and $g(V)$ differ by a unit. The main point is that the normalization of $U$ imposes a congruence on this unit which is sufficiently restrictive to identify it.
\Needspace{6\baselineskip}
\begin{lemma}\label{lem:V}
For this normalized row, $g(V)=V$.
\end{lemma}
\begin{proof}
The identity $V\overline V=s^2$ shows that all prime ideals dividing $(V)$ lie above divisors of $s$. By Lemma~\ref{lem:prime}, $g((V))=(V)$. Thus
\[
u=\frac{g(V)}{V}
\]
is a unit of $\Z[r,w]$. Every embedding of $K$ sends both $V$ and $g(V)$ to evaluations in \eqref{eq:abs}, so every conjugate of $u$ has absolute value one. Lemma~\ref{lem:kron} implies that $u$ is a root of unity.

Choose a prime ideal $P$ above $p$. We have $r\equiv1\pmod P$, hence
\[
V=A(r,w)\equiv A(1,w)=s\pmod P,
\]
\[
g(V)=A(r,w^a)\equiv A(1,w^a)=g(U)=s\pmod P.
\]
As $p\nmid s$, the common residue is nonzero, and therefore $u\equiv1\pmod P$.

If a prime $l\ne p$ divides the order of $u$, some power $v$ of $u$ has order $l$. Since $v\ne1$, we have $1+v+\cdots+v^{l-1}=0$. Reducing this equality modulo $P$, where $v\equiv1$, gives $l=0$ in characteristic $p$, a contradiction. Thus the order of $u$ is a power of $p$.

The field $K$ cannot contain a primitive $p^2$-th root of unity: together with $w$, such a root would generate a cyclotomic subfield of degree $p(p-1)(q-1)$, greater than $[K:\Q]=(p-1)(q-1)$. Hence the order of $u$ divides $p$. In particular, $u$ is a power of $r$ and is fixed by $g$. Iterating $g(V)=uV$ exactly $q-1$ times gives
\begin{equation}\label{eq:u}u^p=1,\qquad u^{q-1}=1.\end{equation}
If $p\nmid q-1$, these equalities imply $u=1$.

It remains to consider $p\mid q-1$. Here $p<q$, and the existence of the proposed row implies $s^2\leq pq<q^2$. Therefore $q\nmid s$. Let $Q$ be a prime ideal above $q$. As $w\equiv1\pmod Q$, we obtain
\[
V\equiv A(r,1)\equiv g(V)\pmod Q.
\]
The residue of $V$ is nonzero, because $V\overline V=s^2$ and $q\nmid s$. Thus $u\equiv1\pmod Q$. If $u\ne1$, its order is $p$, and reduction of $1+u+\cdots+u^{p-1}=0$ modulo $Q$ gives $p=0$ in characteristic $q$, which is impossible. Hence $u=1$ in this case as well, proving $g(V)=V$.
\end{proof}

We now return from the cyclotomic evaluations to the original coefficients. Neither $U$ nor $V$ alone is sufficient for this purpose. Together, however, their invariance forces a polynomial of degree at most $p-1$ to vanish both at $1$ and at a primitive $p$-th root of unity. This is precisely the degree bound needed to separate the blocks.
\Needspace{6\baselineskip}
\begin{lemma}\label{lem:block}
For each $x$, the entries of the normalized block $B_x$ have the form
\begin{equation}\label{eq:block}
(b_{x,0},b_{x,1},\ldots,b_{x,q-1})=(c_x,d_x,\ldots,d_x),
\end{equation}
where $c_x,d_x\in\{0,1,-1\}$.
\end{lemma}
\begin{proof}
Consider the polynomial with coefficients in $L$,
\[
J(X)=\sum_{x=0}^{p-1}\bigl(g(B_x(w))-B_x(w)\bigr)X^x.
\]
At $X=1$ its value is $g(U)-U=0$. At $X=r$ its value is $g(V)-V=0$, because $g$ fixes $r$. Since $[K:L]=p-1$, the minimal polynomial of $r$ over $L$ is $1+X+\cdots+X^{p-1}$. As $\deg J\leq p-1$, there is a constant $C\in L$ such that
\[
J(X)=C(1+X+\cdots+X^{p-1}).
\]
Substituting $X=1$ gives $pC=0$, hence $C=0$. Therefore $g(B_x(w))=B_x(w)$ for every $x$. The restriction of $g$ generates the Galois group of $L/\Q$, so $B_x(w)\in\Q$.

The rational polynomial $B_x(Y)-B_x(w)$ vanishes at $w$ and has degree at most $q-1$. The minimal polynomial of $w$ over $\Q$ is $1+Y+\cdots+Y^{q-1}$. Thus it is a constant multiple of this polynomial, and comparison of the coefficients of $Y,Y^2,\ldots,Y^{q-1}$ gives $b_{x,1}=\cdots=b_{x,q-1}=d_x$. Set $c_x=b_{x,0}$ to obtain \eqref{eq:block}.
\end{proof}

It remains to use the restriction that the coefficients are $0$, $1$ or $-1$. This is where the assumption $q\geq5$ enters: one correlation of a block is already enough to eliminate its repeated entries.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply \eqref{eq:corr} to the shift $(0,1)$. In each block of the form \eqref{eq:block}, exactly two products involve $c_x$, and the remaining $q-2$ products equal $d_x^2$. The correlation of the entire row with this shift is therefore
\begin{equation}\label{eq:positive}
0=\sum_{x=0}^{p-1}\bigl(2c_xd_x+(q-2)d_x^2\bigr).
\end{equation}
If $d_x=0$, the summand is zero. If $d_x=1$ or $-1$, then $d_x^2=1$ and $c_xd_x\geq-1$, so the summand is at least $q-4>0$. All summands are nonnegative, and a nonzero $d_x$ gives a strictly positive one. Equation \eqref{eq:positive} forces $d_x=0$ for every $x$.

The normalized row is consequently supported on the subgroup consisting of positions $(x,0)$. Undoing the common translation places the original support in a coset of this subgroup. Since it contains $p$ positions, no such row can have more than $p$ nonzero entries.

The remaining entries $c_0,\ldots,c_{p-1}$ satisfy
\[
\sum_{x=0}^{p-1}c_xc_{x+h}=\begin{cases}s^2,&h=0,\\0,&h\ne0,\end{cases}
\]
by applying \eqref{eq:corr} with $k=0$. Hence they form the first row of a $\CW(p,s^2)$. Conversely, given such a row of length $p$, place it at the positions $(x,0)$ of a row of length $pq$ and put zero elsewhere. Shifts with nonzero second coordinate have disjoint supports, while the remaining correlations are exactly those of the original row. This produces a $\CW(pq,s^2)$ and completes the proof.
\end{proof}

\section{Applications to particular orders}
The simplest use of Theorem~\ref{thm:main} occurs when the reduced order is smaller than the weight. In that event, it suffices to verify the multiplicative orders in \eqref{eq:condition}; there is no remaining existence problem at the smaller order. We first consider the two examples in which the prime $q$ divides the square root of the weight.

\Needspace{6\baselineskip}
\begin{corollary}\label{cor:155}
There is no circulant weighing matrix of order $155$ and weight $100$.
\end{corollary}
\begin{proof}
Take $p=31$, $q=5$ and $s=10$. Since $31\nmid10$, only the prime $2$ must be tested in \eqref{eq:condition}. Modulo $5$, $2^2\equiv-1$, so $\ord_5(2)=4$. Modulo $31$, $2^5\equiv1$ and $2\not\equiv1$, so $\ord_{31}(2)=5$. As $\gcd(5,4)=1$, Theorem~\ref{thm:main} applies. The $100$ nonzero entries would have to occupy at most $31$ positions, which is impossible.
\end{proof}
In this example one may take $a=2$ in \eqref{eq:g}. The common automorphism fixes $r$ and sends $w$ to $w^2$; equivalently, it acts on the $155$-th roots of unity by raising them to the $32$nd power. The block correlation in \eqref{eq:positive} becomes $2c_xd_x+3d_x^2$. This recovers the five-entry argument of the introduction.

\Needspace{6\baselineskip}
\begin{corollary}\label{cor:1397}
Neither $\CW(1397,484)$ nor $\CW(517,484)$ exists.
\end{corollary}
\begin{proof}
Set $q=11$ and $s=22$. The only prime divisor of $s$ other than $q$ is $2$. Since $2^5\equiv-1\pmod{11}$ and $2^2\not\equiv1\pmod{11}$, its order modulo $11$ is $10$.

For $p=127$, we have $2^7=128\equiv1\pmod{127}$. As $7$ is prime and $2\not\equiv1$, the order is $7$. Since $\gcd(7,10)=1$ and $484>127$, Theorem~\ref{thm:main} excludes $\CW(1397,484)$.

For $p=47$, $2^{23}\equiv1\pmod{47}$ and $2\not\equiv1$. Thus the order is $23$, which is relatively prime to $10$. The same theorem excludes $\CW(517,484)$ because $484>47$.
\end{proof}

The preceding examples involve only one prime divisor of $s$ other than $q$. At order $437$ both $2$ and $3$ occur, and neither divides the order. The same reduction applies, with the arithmetic conditions checked for each prime separately.

\Needspace{6\baselineskip}
\begin{corollary}\label{cor:437}
There is no $\CW(437,k)$ for $k\in\{36,144,324\}$.
\end{corollary}
\begin{proof}
Write $437=23\cdot19$, with $p=23$ and $q=19$. The square roots of the weights are $6,12,18$, whose prime divisors are $2$ and $3$. Modulo $23$, both bases have order $11$: their eleventh powers are $1$ and neither base is $1$. Modulo $19$,
\[
2^9\equiv3^9\equiv-1,\qquad 2^6\equiv3^6\equiv7.
\]
The proper divisors of $18$ all divide either $9$ or $6$, so both bases have order $18$. Since $\gcd(11,18)=1$, Theorem~\ref{thm:main} reduces each case to order $23$. All three weights exceed $23$.
\end{proof}

\section{An infinite family of exclusions}
The example at order $1397$ is not isolated. Keeping $q=11$ and allowing the other prime to vary in a suitable arithmetic progression gives a family in which the order of $2$ modulo $p$ is automatically relatively prime to $10$. The resulting weights can be chosen to lie strictly above the reduced order but below the original order, so that their exclusion is not a consequence of the elementary bound $k\leq n$.

\Needspace{6\baselineskip}
\begin{corollary}\label{cor:family}
For every prime $p\equiv7\pmod{40}$ and every integer $a\geq1$ satisfying
\begin{equation}\label{eq:family} p<121\cdot4^a\leq11p,\end{equation}
there is no $\CW(11p,121\cdot4^a)$. Infinitely many distinct orders occur in this family.
\end{corollary}
\begin{proof}
Set $q=11$ and $s=11\cdot2^a$. The prime $p$ is neither $2$ nor $11$, so $p\nmid s$. Because $p\equiv7\pmod8$, the supplementary law for the quadratic character of $2$ and Euler's criterion give $2^{(p-1)/2}\equiv1\pmod p$. Hence $\ord_p(2)$ divides $(p-1)/2$. The congruence $p\equiv7\pmod{40}$ also gives $(p-1)/2\equiv3\pmod{20}$, so $\gcd(\ord_p(2),10)=1$. We already know $\ord_{11}(2)=10$. Theorem~\ref{thm:main}, together with $s^2>p$, proves nonexistence.

By Dirichlet's theorem on primes in arithmetic progressions, there are infinitely many primes $p\equiv7\pmod{40}$ with $p>121$. For each such prime choose the least integer $a\geq1$ with $121\cdot4^a>p$. Minimality gives $121\cdot4^{a-1}\leq p$, hence $121\cdot4^a\leq4p<11p$. Thus \eqref{eq:family} holds for every such prime, giving infinitely many distinct orders.
\end{proof}

\section{Further parameter pairs}\label{sec:table}
The catalogue of circulant weighing matrices maintained by Gordon \cite{Gordon} provides further examples. Table~\ref{tab:cases} records 24 pairs listed as open for proper matrices in revision \texttt{a0b0e52}, within the range $n\leq1000$, $s\leq19$, and admitting a factorization satisfying \eqref{eq:condition} with $q>5$. The catalogue uses the square root of the weight as its second index; we retain the mathematical weight $s^2$ throughout. The purpose of the table is to exhibit the arithmetic scope of the theorem rather than to assign priority to the individual nonexistence results.

For each row, the final column gives the orders modulo $p$ of the distinct prime divisors $l\ne q$ of $s$, arranged in increasing order of $l$. Each of the corresponding orders modulo $q$ is $q-1$. Where $s=q$, no such prime occurs and a dash is used instead. The entries may be verified directly by modular exponentiation: an integer $h$ is the order of $l$ modulo $p$ if $l^h\equiv1\pmod p$ and $l^{h/t}\not\equiv1\pmod p$ for every prime divisor $t$ of $h$.

\begin{table}[htbp]
\centering
\caption{Applications of the reduction to small orders. The pair $(893,36)$ requires the additional argument below.}\label{tab:cases}
\small
\begin{tabular}{rrrrl}
\toprule
$n$ & $p$ & $q$ & $s^2$ & $\ord_p(l)$ \\
\midrule
299 & 23 & 13 & 169 & -- \\
323 & 19 & 17 & 289 & -- \\
413 & 59 & 7 & 225 & 29, 29 \\
437 & 23 & 19 & 36, 144, 324 & 11, 11 \\
473 & 11 & 43 & 225 & 5, 5 \\
497 & 71 & 7 & 225 & 35, 5 \\
517 & 47 & 11 & 196 & 23, 23 \\
559 & 43 & 13 & 169 & -- \\
583 & 11 & 53 & 225 & 5, 5 \\
611 & 47 & 13 & 196 & 23, 23 \\
667 & 23 & 29 & 36, 144, 324 & 11, 11 \\
671 & 61 & 11 & 169 & 3 \\
689 & 53 & 13 & 169 & -- \\
731 & 43 & 17 & 289 & -- \\
793 & 61 & 13 & 169 & -- \\
799 & 47 & 17 & 289 & -- \\
893 & 47 & 19 & 36, 144, 324 & 23, 23 \\
917 & 131 & 7 & 225 & 65, 5 \\
\bottomrule
\end{tabular}
\end{table}

For 23 of these 24 pairs, $s^2>p$, so nonexistence follows immediately. The exception is $\CW(893,36)$, which reduces to $\CW(47,36)$. We give the remaining argument explicitly.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:47}
There is no $\CW(47,36)$, and consequently no $\CW(893,36)$.
\end{lemma}
\begin{proof}
Both $2$ and $3$ have order $23$ modulo $47$, so they generate the same subgroup of the nonzero residues. In particular, $2$ is a power of both prime divisors of $36$ modulo $47$. As $\gcd(47,36)=1$, McFarland's multiplier theorem (see \cite[Result 3.2]{Tan} or \cite[Theorem 4.1]{AGZ}) gives a translate of the proposed row fixed by multiplication of the position indices by $2$.

The orbits of multiplication by $2$ on the $47$ positions have sizes $1,23,23$. Each orbit must consist entirely of equal entries. Negate the row if necessary so its sum is $6$; it must then contain $(36+6)/2=21$ positive entries. But no union of the three orbits has size $21$. This is a contradiction. Theorem~\ref{thm:main} now excludes $\CW(893,36)$ as well.
\end{proof}

\section{Relation to previous reduction and multiplier results}\label{sec:prior}
The order conditions used here have a natural interpretation in terms of multipliers. In particular, the distinction between the prime-power, coprime and mixed-weight cases is relevant when comparing the preceding applications with existing nonexistence criteria.

Arasu and Ma \cite[Theorem 3.1]{AM} prove a support reduction for prime-power weights under a coprimality hypothesis, and establish, in a more general setting, the repeated-coefficient reduction used in the final part of our proof. In particular, when $s$ is a power of $q$ and $p\nmid q-1$, their theorem already gives the support conclusion. If $p\mid q-1$ in this prime-power case, $s^2\geq q^2>pq$ whenever $s>1$, so nonexistence is immediate. Thus the seven prime-square cases in Table~\ref{tab:cases} are consequences of earlier work.

When $q\nmid s$, the entire order $pq$ is relatively prime to the weight. Lemma~\ref{lem:prime} shows that the residue $t$ satisfying $t\equiv1\pmod p$ and $t\equiv a\pmod q$ is a power of every prime divisor of $s$ modulo $pq$. McFarland's multiplier theorem therefore supplies a translate invariant under multiplication by $t$. Its orbits within each fixed $x$ consist of the position $y=0$ and the $q-1$ nonzero positions. The correlation argument in \eqref{eq:positive} then applies. For example, at order $437$ the residue $t=116$ satisfies
\[
116\equiv2^{55}\equiv3^{187}\pmod{437},
\]
and has residues $1$ modulo $23$ and $2$ modulo $19$. The 17 coprime-weight pairs in Table~\ref{tab:cases} are consequently accessible through the classical multiplier method.

Tan's generalized multiplier theorem \cite[Theorem 3.4]{Tan} also provides a route to the symmetry used here. To see this, consider $D=A(X,w)$ in the group ring $\Z[w][X]/(X^p-1)$. Its involution takes complex conjugates of coefficients and replaces $X$ by $X^{-1}$. Equation \eqref{eq:corr} gives $DD^*=s^2$. Since $p\nmid s$ and Lemma~\ref{lem:prime} establishes the required prime-ideal invariance, the generalized multiplier theorem gives
\[
g(D)=vX^jD
\]
for a root of unity $v\in\Z[w]$ and an integer $j$. Here $g$ fixes $X$ because the associated residue is $1$ modulo $p$. For the normalized row, evaluation at $X=1$ yields $s=vs$, so $v=1$. Iterating the automorphism and evaluating at $X=r$ gives $r^{j(q-1)}V=V$, hence $p\mid j(q-1)$. If $p\nmid q-1$, we have $p\mid j$. If $p\mid q-1$, the prime-over-$q$ argument in Lemma~\ref{lem:V} gives $g(V)=V$, and evaluation of the multiplier identity again gives $p\mid j$. In both cases $g(D)=D$, from which the block reduction follows.

The two-character proof given in Section~3 derives the same invariance without invoking the generalized multiplier theorem. In this sense the reduction is a concrete consequence of the cyclotomic structure at order $pq$, rather than a replacement for the general multiplier theory. Its useful feature in the mixed-weight case is that only the prime $p$ is required to be coprime to $s$.

Arasu's reduction theorem \cite[Theorem 4]{Arasu} shows that if an odd prime divides both the order and the square root of the weight, and some power of that prime is $-1$ modulo the prime-to-that-prime part of the order, then the matrix cannot exist. Thus, for distinct odd primes $p,q$, if $p\mid s$ and $\ord_q(p)$ is even, there is no $\CW(pq,s^2)$. This is an established obstruction and is separate from Theorem~\ref{thm:main}, which assumes $p\nmid s$.

For the examples in Corollary~\ref{cor:1397}, the shared prime is $11$. At order $517=47\cdot11$, $11^{23}\equiv-1\pmod{47}$, so Arasu's theorem already gives nonexistence. At order $1397=127\cdot11$, however, $11^{63}\equiv1\pmod{127}$. Its order is therefore odd, and no power of $11$ can be $-1$ modulo $127$. The shared-prime self-conjugacy hypothesis fails in the latter case. Corollary~\ref{cor:1397} nevertheless follows from the support reduction.

\Needspace{10\baselineskip}
\section{Final remarks}
The restriction on the support in Theorem~\ref{thm:main} is stronger than a numerical bound on the weight. Once the common translation is made, the entire first row is obtained by embedding a row of order $p$ into the larger cyclic group. Thus, even when $s^2\leq p$, an independent nonexistence result at prime order $p$ can be transferred to order $pq$, as in the pair $(893,36)$.

The proof also indicates where a further extension would require a different argument. The arithmetic hypotheses ensure that the $q-1$ nonzero residue classes in a block cannot be distinguished by its character value. A weaker hypothesis may allow more than one orbit among those classes. In that situation the block correlation need not have a fixed sign, and the last step of the proof does not carry over directly. Even with the single-orbit condition, $q=3$ is exceptional because $2cd+(q-2)d^2$ can be negative. Additional correlations would therefore be needed to obtain a comparable support restriction in those settings.

\section*{Acknowledgement}
I thank Daniel M. Gordon for suggesting that the order-$155$ argument be examined for primes $q>5$.


\begin{thebibliography}{9}
\bibitem{Arasu} K. T. Arasu, A reduction theorem for circulant weighing matrices, \emph{Australas. J. Combin.} \textbf{18} (1998), 111--114. \url{https://ajc.maths.uq.edu.au/pdf/18/ocr-ajc-v18-p111.pdf}.
\bibitem{AM} K. T. Arasu and S. L. Ma, Some new results on circulant weighing matrices, \emph{J. Algebraic Combin.} \textbf{14} (2001), 91--101. \href{https://doi.org/10.1023/A:1011903510338}{doi:10.1023/A:1011903510338}.
\bibitem{AGZ} K. T. Arasu, D. M. Gordon and Y. Zhang, New nonexistence results on circulant weighing matrices, \emph{Cryptogr. Commun.} \textbf{13} (2021), 775--789. \href{https://doi.org/10.1007/s12095-021-00492-0}{doi:10.1007/s12095-021-00492-0}.
\bibitem{Gordon} D. M. Gordon, \emph{The La Jolla Circulant Weighing Matrix Repository}, online database, \url{https://dmgordon.org/circulant-weighing-matrices/}.
\bibitem{LS} K. H. Leung and B. Schmidt, The field descent method, \emph{Des. Codes Cryptogr.} \textbf{36} (2005), 171--188.
\bibitem{Tan} M. M. Tan, Group invariant weighing matrices, \emph{Des. Codes Cryptogr.} \textbf{86} (2018), 2677--2702. \href{https://doi.org/10.1007/s10623-018-0466-5}{doi:10.1007/s10623-018-0466-5}.
\bibitem{Wash} L. C. Washington, \emph{Introduction to Cyclotomic Fields}, 2nd ed., Graduate Texts in Mathematics, vol. 83, Springer, New York, 1997.
\end{thebibliography}
\end{document}